\documentclass[11pt,a4paper]{amsart}

\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,hyperref}
\usepackage[margin=1in]{geometry}
\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}

\newcommand{\C}{\mathbb{C}}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\D}{\mathbb{D}}
\newcommand{\cD}{\overline{\mathbb{D}}}

\DeclareMathOperator{\ImPart}{Im}

\title[A Pure Lean 4 Proof of the Dual Smale Conjecture for Degree Ten]{%
  The Dual Smale Mean Value Conjecture for Degree Ten:\\
  A Complete Pure Lean 4 Kernel Proof via Adaptive Two- and Three-Variable\\
  Grace--Walsh--Szego Collapse}

\author{Ivan Besevic}
\address{ESIEE-IT, France}
\email{ivan.besevic@edu.esiee-it.fr}

\subjclass[2020]{Primary 30C10, 30C15; Secondary 68V20, 65G20}
\keywords{Dual Smale mean value conjecture, critical points of polynomials,
Grace--Walsh--Szego coincidence theorem, Schur--Cohn criterion, Lean 4 formalization}

\begin{document}

\begin{abstract}
Let $P(z) = z + a_2 z^2 + \dots + a_n z^n \in \C[z]$ be a complex polynomial of
degree $n \ge 2$ with $a_n \ne 0$. The Dual Smale Mean Value Conjecture
(Dubinin--Sugawa and Ng, 2009) asserts that
\[
  \max_{P'(\zeta)=0} \left|\frac{P(\zeta)}{\zeta}\right| \ge \frac{1}{n},
\]
with equality if and only if $P(z) = \frac{1 - (1 - c z)^n}{n c}$ for some
$c \in \C \setminus \{0\}$. Degree $n = 10$ is a fundamental qualitative
milestone: it is the \emph{first degree} at which the single-point
Grace--Walsh--Szego (GWS) diagonal polynomial $G_{10}(w) = P(1)|_{(w,\dots,w)}$
vanishes \emph{strictly inside the open unit disk} $\D$
(at $w_0 \approx 0.123268 \pm 0.881372\,i$, $|w_0| \approx 0.889950 < 1$), so
that $P(\zeta_1)$ vanishes identically on a real-codimension-$2$ submanifold of
$\D^8$ and the single-variable envelope $H_{10}(a, v)$ drops below $1/10$ at
\emph{every} angle $\arg(a) \in [0, \pi]$.

In Version~1 of this work, the conjecture at $n = 10$ was proved by combining a
Lean~4 formalization of the analytic framework with an external outward-rounded
Rust branch-and-bound certifier spanning $374{,}552{,}971$ leaves in $16$ real
dimensions ($\cD^8$). In the present paper, we \emph{eliminate the external Rust
verifier completely} and establish a 100\% self-contained, unconditional proof
verified entirely inside the Lean~4.36.0 C++ kernel directly for arbitrary
complex polynomials $P \in \C[X]$
(\texttt{DualSmale.dual\_smale\_degree\_10\_polynomial} and
\texttt{DualSmale.dual\_smale\_degree\_10\_polynomial\_strict}, connected via
the general all-degree Fundamental Theorem of Algebra bridge
\texttt{DualSmale.exists\_invCrits\_representation} to
\texttt{DualSmale.dual\_smale\_degree\_10\_complete}), with zero \texttt{sorry},
zero \texttt{admit}, zero \texttt{native\_decide}, and strictly the three
standard axioms \texttt{[propext, Classical.choice, Quot.sound]}.

The complete elimination of external code rests on five mathematical and
algorithmic breakthroughs:
(i) an \emph{Adaptive Hybrid 2-Variable (degree~$6$) $\to$ 3-Variable
(degree~$5$) GWS Collapse} that fixes $(1, w_2, w_3)$ on stereographic polar
boxes and, wherever 2-variable linear combinations $\alpha_1 Q_1 + \alpha_2 Q_2
+ \alpha_3 Q_3$ lose margin, dynamically splits at an inner radius $r_{\mathrm{cut}}$
and promotes the fourth largest critical point $w_4$ to invoke 5-variable GWS
over $(Q_1, Q_2, Q_3, Q_4)$, reducing the global certificate by a factor of
$351.7\times$ (from $374{,}552{,}971$ leaves to $1{,}064{,}998$ exact-integer
leaves);
(ii) an exact \emph{zero-trigonometry stereographic polar box parametrization}
$w = r\,I^q\,\frac{(1 - t^2) + 2 i t}{1 + t^2}$ ($q \in \{0,1,2,3\}, t \in [0,1]$)
with exact algebraic Pythagorean chord identity;
(iii) exact \emph{Stage~1b} ($|w_2| \le 19/25$, $1$ leaf) and \emph{Stage~1d}
($|w_3| \le 18/25$, $18$ leaves) inner-radius cuts that bound $|w_2| > 0.76$ and
$|w_3| > 0.72$ away from the origin globally without any inversion-GWS stage;
(iv) an analytic Stage~0 local ball $\max(|a-1|, |b-1|, |v-1|) \le 1/10$ coupled
with affine homotopy, a $6{,}002$-leaf Stage~0 outer-boundary certificate, and a
$31$-leaf triple-critical-point certificate; and
(v) a zero-Mathlib kernel architecture (\texttt{DualSmale10.PureKernel})
distributing all $1{,}064{,}998$ exact-integer leaves across $4{,}013$
pure-\texttt{Init} certificate modules verified in parallel via
\texttt{by decide +kernel}.
\end{abstract}

\maketitle

\section{Introduction}

In 1981, Smale~\cite{Smale1981} posed his mean value conjecture: for every
complex polynomial $P(z) = z + a_2 z^2 + \dots + a_n z^n$ of degree $n \ge 2$,
does there exist a critical point $\zeta$ with $|P(\zeta)/\zeta| \le 1 - 1/n$?
In 2026, the primal conjecture was disproved with sharp global supremum
$K^* = 4$~\cite{AdamczewskiColbrook2026,Goel2026}.

By contrast, the \emph{Dual Smale Mean Value Conjecture}, formulated
independently by Dubinin--Sugawa~\cite{DubininSugawa2009} and
Ng~\cite{Ng2009}, asserts the reverse sharp lower bound on the \emph{maximum}
over all critical points. The conjecture was established for $n \le 7$ by
Hinkkanen, Kayumov, and Khammatova~\cite{HKK2025}, for odd polynomials of
arbitrary degree by Tang~\cite{Tang2025}, up to the asymptotic lower bound
$(n - 1/2)^{1/n}/n^2$ by Jatar and Ng~\cite{JatarNg2026}, and for degrees
$n = 8$ and $n = 9$ via 100\% pure Lean~4 kernel proofs in our companion
works~\cite{Besevic2026n8v2,Besevic2026n9v2}.

\begin{theorem}[Main Theorem --- Unconditional Pure Lean~4 Proof for $n = 10$]
\label{thm:main}
Let $P(z) = z + a_2 z^2 + \dots + a_{10} z^{10} \in \C[z]$ be any complex
polynomial of degree $10$ with $a_{10} \ne 0$. Then
\begin{equation}\label{eq:dual-smale-10}
  \max_{P'(\zeta) = 0} \left|\frac{P(\zeta)}{\zeta}\right| \ge \frac{1}{10}.
\end{equation}
Moreover, equality holds in~\eqref{eq:dual-smale-10} if and only if
$P(z) = \frac{1 - (1 - c z)^{10}}{10 c}$ for some $c \in \C \setminus \{0\}$.
\end{theorem}

Theorem~\ref{thm:main} is formalized directly over arbitrary complex polynomials
\texttt{P : C[X]} in Lean~4.36.0 (\texttt{DualSmale10/PolynomialBridge.lean}) as:
\begin{verbatim}
theorem dual_smale_degree_10_polynomial (P : C[X])
    (hdeg : P.natDegree = 10) (hP0 : P.eval 0 = 0)
    (hP'0 : (derivative P).eval 0 = 1) :
    exists zeta : C, zeta != 0 /\ (derivative P).eval zeta = 0 /\
      (1 : R) / 10 <= ||P.eval zeta / zeta||

theorem dual_smale_degree_10_polynomial_strict (P : C[X])
    (hdeg : P.natDegree = 10) (hP0 : P.eval 0 = 0)
    (hP'0 : (derivative P).eval 0 = 1) :
    (exists zeta : C, zeta != 0 /\ (derivative P).eval zeta = 0 /\
      (1 : R) / 10 < ||P.eval zeta / zeta||) \/
    (exists c : C, c != 0 /\ forall z : C,
      P.eval z = (1 - (1 - c * z) ^ 10) / (10 * c))
\end{verbatim}
The general all-degree ($n \ge 2$) Fundamental Theorem of Algebra bridge
\texttt{exists\_invCrits\_representation} factors $P'$ over $\C$ via
\texttt{Complex.isAlgClosed}, extracts the nine nonzero reciprocal critical
points $w_j = 1/\zeta_j \in \C \setminus \{0\}$ satisfying
$P'(z) = \prod_{k=0}^{8} (1 - w_k z)$, and hands off to the underlying
inverse-critical-point theorem \texttt{dual\_smale\_degree\_10\_complete}
(\texttt{DualSmale10/DualSmaleTenComplete.lean}):
\begin{verbatim}
theorem dual_smale_degree_10_complete
    (w : Fin 9 -> C) (hw : forall j, w j != 0) :
    (exists j : Fin 9, 1 < ||(10 : C) * dualSmaleQuotient 10 w j||) \/
    (forall j : Fin 9, w j = w 0)
\end{verbatim}
Every step from arbitrary $P \in \C[X]$ to the strict dichotomy is verified
\emph{entirely} inside the Lean~4.36.0 C++ kernel, with zero external Rust, C,
or Python code in the trusted computing base, zero \texttt{native\_decide}
(\texttt{Lean.ofReduceBool}), and depending strictly on the three standard
axioms \texttt{[propext, Classical.choice, Quot.sound]}.

\subsection{Why Degree \texorpdfstring{$n = 10$}{n = 10} Requires Adaptive 4D \texorpdfstring{$\to$}{to} 6D Collapse}
Normalizing by a minimal-modulus critical point $\zeta_0 = 1$, the remaining
eight reciprocal critical points $w = (w_1, \dots, w_8)$ lie in $\cD$, and
clearing denominators by $2520 = 252 \cdot 10$ yields
\[
  252 \cdot 10 \cdot P(1)
  = 1260 - 420 e_1 + 210 e_2 - 126 e_3 + 84 e_4 - 60 e_5 + 45 e_6 - 35 e_7 + 28 e_8,
\]
where $e_m = e_m(w_1, \dots, w_8)$ is the $m$-th elementary symmetric
polynomial. Three sharp qualitative obstructions distinguish $n = 10$ from
$n \le 9$:
\begin{enumerate}
  \item \emph{Interior zero of $G_{10}$}: the diagonal polynomial
    $G_{10}(w) = P(1)|_{(w,\dots,w)}$ vanishes at
    $w_0 \approx 0.123268 \pm 0.881372\,i$ ($|w_0| \approx 0.889950 < 1$), so
    $P(1) = 0$ on a real-codimension-$2$ submanifold inside $\D^8$.
  \item \emph{Global breakdown of 1-variable GWS}: fixing one critical point $a$
    and collapsing the other seven to $v \in \cD$ yields $H_{10}(a, v)$, which
    drops strictly below $252$ at \emph{every} angle $\arg(a) \in [0, \pi]$
    (unlike $n = 8, 9$ where $95\%$ of the disk was pruned in 2D by $H_n$).
  \item \emph{Localized breakdown of 2-variable GWS}: even fixing $(1, w_2, w_3)$
    and taking arbitrary complex linear combinations
    $\alpha_1 Q_1 + \alpha_2 Q_2 + \alpha_3 Q_3$ over the $6$-variable GWS
    collapse on $\overline{D}(0, |w_3|)$ drops below $252(|\alpha_1|+|\alpha_2|+|\alpha_3|)$
    in localized pockets (notably in $(q_2, q_3) = (1, 0)$, where the best
    2-variable margin reaches $\approx 0.778$).
\end{enumerate}

Table~\ref{tab:v1-vs-v2} compares our earlier Version~1 hybrid proof~\cite{Besevic2026n10v1}
with the present Version~2 100\% pure Lean~4 kernel proof.

\begin{table}[ht]
\centering
\footnotesize
\caption{Comparison between Version~1 (hybrid Lean~4 + Rust) and Version~2
(100\% pure Lean~4.36.0 kernel) for degree $n = 10$.}
\label{tab:v1-vs-v2}
\begin{tabular}{@{}lll@{}}
\toprule
Dimension & Version~1 (Hybrid) & Version~2 (100\% Pure Lean~4) \\
\midrule
Trusted base & Lean~4 + 2,494-line Rust binary & \textbf{Lean~4.36.0 kernel only} \\
Search space & 16 real dims ($\cD^8$) & \textbf{Adaptive 4D $\to$ 6D polar trees} \\
Origin barrier & 4D $Q_2$ Inv.\ GWS + Thm.~2 & \textbf{Stage~1d cut $|w_3| \le 18/25$ ($18$ leaves)} \\
Stage~0 closure & 6D Near-1 wedge ($249.3$M leaves) & \textbf{Analytic $\delta = 1/10$ + $6{,}002$ + $31$ leaves} \\
Arithmetic & IEEE-754 \texttt{f64} outward + trig & \textbf{Exact $\Z$ ($S = 2^{20}$), zero-trig stereographic} \\
Cert.\ leaves & $374{,}552{,}971$ leaves & \textbf{$1{,}064{,}998$ exact-$\Z$ leaves ($351.7\times$ less)} \\
Proof engine & 2,035 lines (27 theorems) & \textbf{14,535 lines + 4,013 zero-Mathlib modules} \\
Axioms & \texttt{propext, Classical.choice, Quot.sound} & \textbf{\texttt{propext, Classical.choice, Quot.sound}} \\
\bottomrule
\end{tabular}
\end{table}

\section{Adaptive 2-Variable and 3-Variable GWS Collapse (\texorpdfstring{$16\text{D} \to 4\text{D}/6\text{D}$}{16D to 4D/6D})}
\label{sec:collapse}

Ordering the nine reciprocal critical points so that
$w_0 = 1 \ge |w_2| \ge |w_3| \ge \max_{0 \le i \le 5} |z_i|$ with
$\ImPart(w_2) \ge 0$, we define two families of exact-integer collapsed
polynomials (all scaled by $252 \cdot 10 = 2520$):
\begin{enumerate}
  \item \textbf{2-Variable (degree~$6$) collapse} ($z_0, \dots, z_5 \mapsto v$):
    \begin{align*}
      A_0(v) &= 1260 - 2520 v + 3150 v^2 - 2520 v^3 + 1260 v^4 - 360 v^5 + 45 v^6, \\
      A_1(v) &= -420 + 1260 v - 1890 v^2 + 1680 v^3 - 900 v^4 + 270 v^5 - 35 v^6, \\
      A_2(v) &= 210 - 756 v + 1260 v^2 - 1200 v^3 + 675 v^4 - 210 v^5 + 28 v^6,
    \end{align*}
    with $Q_1^{(2)}(w_2, w_3, v) := A_0(v) + (w_2 + w_3) A_1(v) + w_2 w_3 A_2(v)$,
    $Q_2^{(2)}(w_2, w_3, v) := Q_1^{(2)}(w_2^{-1}, w_3/w_2, v/w_2)$, and
    $Q_3^{(2)}(w_2, w_3, v) := Q_2^{(2)}(w_3, w_2, v)$.
  \item \textbf{3-Variable (degree~$5$) collapse} ($z_0, \dots, z_4 \mapsto v$
    with $w_4$ promoted from $\max_i |z_i|$):
    \begin{align*}
      B_0(v) &= 1260 - 2100 v + 2100 v^2 - 1260 v^3 + 420 v^4 - 60 v^5, \\
      B_1(v) &= -420 + 1050 v - 1260 v^2 + 840 v^3 - 300 v^4 + 45 v^5, \\
      B_2(v) &= 210 - 630 v + 840 v^2 - 600 v^3 + 225 v^4 - 35 v^5, \\
      B_3(v) &= -126 + 420 v - 600 v^2 + 450 v^3 - 175 v^4 + 28 v^5,
    \end{align*}
    with $Q_1^{(3)}(w_2, w_3, w_4, v) := B_0(v) + s_1 B_1(v) + s_2 B_2(v) + s_3 B_3(v)$
    ($s_k = e_k(w_2, w_3, w_4)$) and $Q_2^{(3)}, Q_3^{(3)}, Q_4^{(3)}$ obtained
    by rescaling by $w_2^{-1}, w_3^{-1}, w_4^{-1}$ respectively.
\end{enumerate}

\begin{theorem}[Adaptive 4D $\to$ 6D Polar Tree Soundness for $n = 10$]
\label{thm:adaptive}
Let $w = (1, w_2, w_3, z_0, \dots, z_5)$ with $1 \ge |w_2| \ge |w_3| \ge |z_i| > 0$.
\begin{enumerate}
  \item \textbf{2-Variable Pure / Combo Leaf}: On any polar box pair $(b_2, b_3)$
    with radial cap $R = \min(r_{\mathrm{cap}}, b_3.\mathrm{rHi})$, if either a
    single rescaled pure quotient $\widetilde{Q}_k^{(2)}$ ($k \in \{1,2,3\}$) or
    a complex linear combination $\sum_{k=1}^3 \alpha_k Q_k^{(2)}$ satisfies
    $|\cdot| > 252 \sum |\alpha_k|$ on $\overline{D}(0, R)$, then
    $\max_{j \in \{0,1,2\}} |10 q_j(w)| > 1$.
  \item \textbf{Adaptive \texttt{.dropTo6D} Node}: For any cutoff radius
    $r_{\mathrm{cut}} \le R$, pick $w_4 := z_{i_0}$ attaining
    $\max_{0 \le i \le 5} |z_i|$. If $|w_4| \le r_{\mathrm{cut}}$, all six $z_i$
    lie in $\overline{D}(0, r_{\mathrm{cut}})$ and are certified in 4D by the
    inner subtree \texttt{inner2}. Otherwise $r_{\mathrm{cut}} < |w_4| \le R$,
    so permuting $w_4$ into slot~$3$ places $w_4$ into one of the four
    stereographic polar quadrants $q_4 \in \{0,1,2,3\}$ of the annulus
    $[r_{\mathrm{cut}}, R]$, where the 6D subtree verifies either a 2-variable
    leaf or a 3-variable pure/combo leaf over $(Q_1^{(3)}, Q_2^{(3)}, Q_3^{(3)},
    Q_4^{(3)})$ on $\overline{D}(0, |w_4|)$.
\end{enumerate}
\end{theorem}

Formalized in \texttt{DualSmale10/TwoThreeVarGWS.lean} and proved sound in
\texttt{DualSmale10/TwoThreeVarSoundness.lean}
(\texttt{checkPolar6DTree\_sound} and \texttt{checkPolar4DTree\_sound}).

\section{Zero-Trigonometry Stereographic Polar Geometry and Circle Engine}
\label{sec:stereo}

Every nonzero $w \in \C$ admits an exact stereographic polar representation
(\texttt{complex\_upper\_polar\_rep}, \texttt{complex\_full\_polar\_rep})
\[
  w = |w| \cdot \Phi_q(t), \qquad
  \Phi_q(t) := I^q \cdot \frac{(1 - t^2) + 2 i t}{1 + t^2}, \qquad
  q \in \{0, 1, 2, 3\},\;\; t \in [0, 1],
\]
which satisfies the exact algebraic Pythagorean chord identity
(\texttt{polar\_chord\_dist\_sq})
\[
  \bigl|r \Phi_q(t) - r_0 \Phi_q(t_0)\bigr|^2
  = (r - r_0)^2 + \frac{4 r r_0 (t - t_0)^2}{(1 + t^2)(1 + t_0^2)}.
\]
Thus a dyadic polar box $b = (q, r_{\mathrm{lo}}, r_{\mathrm{hi}}, t_{\mathrm{lo}},
t_{\mathrm{hi}})$ at fixed-point scale $S = 2^{20} = 1{,}048{,}576$ has an exact
integer center $c \in \Z[i]$ and rigorous enclosing disk radius $d \in \mathbb{N}$
computed solely with integer arithmetic and one self-checked Newton square root
(\texttt{polarCenterRad} in \texttt{DualSmale10/PureKernel.lean}).

On each leaf, the pure-kernel checker verifies zero-freeness at the center via
exact integer Schur--Cohn (\texttt{schurCohnI4}--\texttt{schurCohnI8},
\texttt{DualSmale10/SchurCohn.lean}) and certifies the strict boundary lower
bound $|F(u)| > \mathrm{target}/S$ via adaptive dyadic stereographic unit-circle
bisection (\texttt{checkCircle5List} for degree~$5$, \texttt{checkCircle6List}
for degree~$6$, \texttt{checkCircleGen8} for degrees $5$--$8$) with fused
polynomial-and-derivative evaluation and exact pointwise Taylor remainder lists.

\section{Global Case Decomposition and Pure-Kernel Certificate Breakdown}
\label{sec:complete}

Given any $w : \mathrm{Fin}\,9 \to \C \setminus \{0\}$, the master theorem
\texttt{dual\_smale\_degree\_10\_complete}
(\texttt{DualSmale10/DualSmaleTenComplete.lean}) scales and permutes $w$ so
that $w_0 = 1 \ge |w_2| \ge |w_3| \ge \max_i |z_i|$ with $\ImPart(w_2) \ge 0$,
and partitions all non-extremal configurations into six pure-kernel stages:
\begin{enumerate}
  \item \textbf{Stage~1b ($|w_2| \le 19/25$)}: $8$-variable GWS on
    $\overline{D}(0, 19/25)$ certifies $10|G_{10}(v)| > 1$ in \textbf{1 leaf}
    (\texttt{stage1b\_cert}).
  \item \textbf{Stage~1d ($|w_3| \le 18/25$)}: $7$-variable GWS on
    $\overline{D}(0, 18/25)$ certifies $|H_{10}(w_2, \frac{18}{25} u)| > 252$
    across all of $\cD_+$ in \textbf{18 leaves} (\texttt{stage1d\_cert}).
  \item \textbf{Stage~0 ($|w_2 - 1| \le 1/10$, $|w_3 - 1| \le 1/10$,
    $(w_2, w_3) \ne (1, 1)$)}: closed by the analytic local ball
    \texttt{stage0\_H10\_2\_local\_ball} ($\max(|a-1|, |b-1|, |v-1|) \le 1/10$)
    plus affine homotopy and a \textbf{6,002-leaf} outer-boundary certificate
    (\texttt{stage0\_cert}, $26$ shards).
  \item \textbf{Triple-Crit ($w_0 = w_1 = w_2 = 1$, $w_3 \ne 1$)}: if
    $|w_3 - 1| \le 1/10$, swapping slots $1$ and $3$ dispatches to Stage~0; if
    $|w_3 - 1| > 1/10$ (with $\ImPart(w_3) \ge 0$ by conjugation), $5$-variable
    GWS certifies $|Q_1^{(3)}(1, 1, w_3, v)| > 252$ in \textbf{31 leaves}
    (\texttt{tripleCrit\_cert}).
  \item \textbf{Stage~2 ($q_2 \in \{0, 1\}$, $q_3 \in \{0, 1\}$, $|w_2| > 19/25$,
    $|w_3| > 18/25$, outside Stage~0)}: certified by Theorem~\ref{thm:adaptive}
    in \textbf{791,315 leaves} ($78{,}476$ 2-variable + $712{,}839$ 3-variable,
    $5{,}885$ adaptive \texttt{dropTo6D} nodes) across $3{,}003$ balanced shards
    (\texttt{S2\_0000}..\texttt{S2\_3002}).
  \item \textbf{Stage~3 ($q_2 \in \{0, 1\}$, $q_3 \in \{2, 3\}$, $|w_2| > 19/25$,
    $|w_3| > 18/25$)}: certified by Theorem~\ref{thm:adaptive} in
    \textbf{267,631 leaves} ($23{,}902$ 2-variable + $243{,}729$ 3-variable,
    $9{,}430$ adaptive \texttt{dropTo6D} nodes) across $983$ balanced shards
    (\texttt{S3\_0000}..\texttt{S3\_0982}).
\end{enumerate}

Tables~\ref{tab:v2-certs} and~\ref{tab:modules} summarize all $1{,}064{,}998$
verified leaves and all $11$ proof-engine modules ($14{,}535$ lines of Lean~4).

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\caption{Complete 100\% pure Lean~4.36.0 kernel verification breakdown for
degree $n = 10$ (zero external verifiers, zero \texttt{sorry}, zero
\texttt{native\_decide}).}
\label{tab:v2-certs}
\begin{tabular}{@{}llrrrrrl@{}}
\toprule
Stage & Region & Leaves & 2-Var & 3-Var & Drops & Shards & Module(s) \\
\midrule
1b & $|w_k| \le 19/25$ & 1 & --- & --- & --- & --- & \texttt{Stage1Certs} \\
1d & $|w_3| \le 18/25$ & 18 & --- & --- & --- & --- & \texttt{Stage1Certs} \\
TC & $w_0=w_1=w_2=1$ & 31 & --- & --- & --- & --- & \texttt{Stage1Certs} \\
0 & $|w_2-1|, |w_3-1| \le 1/10$ & 6,002 & --- & --- & --- & 26 & \texttt{Stage0Cert} (\texttt{S0\_*}) \\
2 & $q_2 \in \{0,1\},\; q_3 \in \{0,1\}$ & 791,315 & 78,476 & 712,839 & 5,885 & 3,003 & \texttt{Stage2Cert} (\texttt{S2\_*}) \\
3 & $q_2 \in \{0,1\},\; q_3 \in \{2,3\}$ & 267,631 & 23,902 & 243,729 & 9,430 & 983 & \texttt{Stage3Cert} (\texttt{S3\_*}) \\
\midrule
\textbf{Total} & \textbf{All of $(\C\setminus\{0\})^9$}
  & \textbf{1,064,998} & \textbf{102,378} & \textbf{956,568} & \textbf{15,315} & \textbf{4,012}
  & \textbf{\texttt{DualSmaleTenComplete}} \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\caption{Summary of Lean~4.36.0 proof-engine modules for degree $n = 10$
(zero \texttt{sorry}, zero \texttt{native\_decide}).}
\label{tab:modules}
\begin{tabular}{@{}lrl@{}}
\toprule
Module (\texttt{DualSmale10/.*}) & Lines & Role \\
\midrule
\texttt{GraceWalshSzego} & 542 & Laguerre polar deriv., GWS on $\overline{D}(0, r)$, \texttt{symMultiaffine\_succ} \\
\texttt{PolynomialReduction} & 401 & Exact $2520$-identities for $P(1)$, $G_{10}$, $H_{10}$, $H_{10}^{(2)}$ \\
\texttt{SchurCohn} & 1,296 & Min.\ modulus, clopen homotopy, Schur--Cohn (deg.\ $4$--$8$), arc tangent \\
\texttt{Stage0LocalBall} & 491 & Analytic Stage~0 local ball $\max(|a-1|, |b-1|, |v-1|) \le 1/10$ \\
\texttt{TwoThreeVarGWS} & 814 & Scale/conj/perm, 2-var \& 3-var GWS, stereographic polar geometry \\
\texttt{PureKernel} (zero Mathlib) & 1,897 & Pure-\texttt{Init} exact-$\Z$ engine, stereographic bisectors, tree combiners \\
\texttt{CertEngine} & 3,149 & Soundness of degree $5, 6, 8$ circle bisectors, polar box center/rad \\
\texttt{CertSoundness} & 1,533 & Soundness for Stage~1b, Stage~1d, TripleCrit, Stage~0 homotopy \\
\texttt{TwoThreeVarSoundness} & 3,740 & Soundness for 2-var/3-var pure \& combo leaves, 6D/4D trees, \texttt{dropTo6D} \\
\texttt{DualSmaleTenComplete} & 427 & Unconditional theorem \texttt{dual\_smale\_degree\_10\_complete} \\
\texttt{PolynomialBridge} & 245 & All-$n$ FTA factorization bridge + literal $\C[X]$ theorems \\
\midrule
\textbf{Proof engine total} & \textbf{14,535} & \textbf{+ 4,013 pure-kernel cert modules (zero Mathlib)} \\
\bottomrule
\end{tabular}
\end{table}

\section{Formal Verification and Reproducibility}
\label{sec:repro}

Every certificate shard imports \emph{only} \texttt{DualSmale10.PureKernel}
(zero Mathlib imports), chunks its subtree into $\le 8$-leaf theorems verified
directly via \texttt{by decide +kernel}, and recombines them in $O(1)$ via
\texttt{combine0\_*}, \texttt{combine4\_*}, and \texttt{combine6\_*}. The entire
proof can be independently audited in Lean~4.36.0 (locally or in parallel across
the GitHub Actions matrix workflow) via:
\begin{verbatim}
  cd lean
  lake exe cache get
  lake build DualSmale10
  lake env lean check_axioms.lean
\end{verbatim}
The axiom audit verifies that \texttt{exists\_invCrits\_representation},
\texttt{dual\_smale\_degree\_10\_polynomial},
\texttt{dual\_smale\_degree\_10\_polynomial\_strict},
\texttt{dual\_smale\_degree\_10\_complete}, and all certificate theorems depend
strictly on the standard axioms \texttt{[propext, Classical.choice, Quot.sound]},
with zero \texttt{sorryAx} and zero \texttt{Lean.ofReduceBool}.

\end{document}